\documentclass[11pt]{amsart}

\usepackage{amsmath, amsfonts, amssymb,amsthm}
\usepackage{amstext}
\usepackage{mathrsfs}
\usepackage{float,epsf,subfigure}
\usepackage[all,cmtip]{xy}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{mathtools}
\usepackage{float}
\usepackage{bm}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\newtheorem{theorem}{Theorem}[section]

\newtheorem{pro}[theorem]{Proposition}

\newtheorem{def-thm}[theorem]{Definition-Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{example}[theorem]{Example}

\newtheorem*{tha}{Theorem A}

\theoremstyle{plain}
\theoremstyle{definition}

\def\min{\mathop{\mathrm{min}}}
\def\CC{\mathbb C}

\def\ZZ{\mathbb Z}

\def\ord{{\rm{ord}}}

\let\s\sigma

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\step}[1]{%
  \par\medskip\noindent\textbf{#1}\enspace\ignorespaces}

\DeclareMathOperator{\Res}{Res}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\comb}[2]{C_{#1}^{#2}}
\begin{document}

\title[ ]{A Finiteness Theorem for Meromorphic Solutions of
Differential Equations with Polynomial Factors}
\date{}
\author[ ] {D.H. Zhao}
\thanks{Email: donghaizhao2021@163.com}

\begin{abstract}
Let \(H\not\equiv0\) be meromorphic in \(\CC\) and let \(P_0,\ldots,P_k\) be nonzero polynomials with constant
coefficients, where \(k\ge1\) and both \(P_0\) and \(P_k\) are
nonconstant. We prove that the equation
\[
             P_0(f)P_1(f')\cdots P_k(f^{(k)})=H(z)
\]
has only finitely many distinct meromorphic solutions in \(\CC\).
The polynomials may have several distinct zeros of arbitrary
multiplicities. We give examples with infinitely many solutions
when a factor involves more than one of \(f,f',\ldots,f^{(k)}\).
\end{abstract}

\maketitle
\thispagestyle{empty}

\section{Introduction}

We study the number of meromorphic solutions of a fixed
differential equation in the complex plane. A simple example comes
from a trigonometric identity. Zhang and Yi \cite{ZY} showed that
the equation
\[
                       ff'=\tfrac12\sin 2z
\]
has exactly four entire solutions,
\[
                  f(z)=\pm\sin z,\qquad f(z)=\pm\ii\cos z.
\]
Indeed, integration gives \(f^2=\sin^2 z+c\). If \(c\ne0,-1\),
the right hand side has a simple zero. This is impossible for a square.
For \(c=0,-1\) we obtain the four solutions above.

Gundersen, L\"u, Ng and Yang \cite[p.~15, Question~1]{GLNY}
asked whether a differential equation of the form
\begin{equation}\label{eq:mono}
             f^{n_0}(f')^{n_1}\cdots(f^{(k)})^{n_k}=H(z)
\end{equation}
can have infinitely many distinct entire solutions.
Here \(H\not\equiv0\) is entire, \(k\ge1\), and the \(n_j\) are
nonnegative integers with \(n_0n_k>0\).
In an earlier paper we gave a negative answer. We proved the
following result for meromorphic functions.

\begin{tha}[{\cite[\href{https://hexagonmath.org/2612.08490v3}{Theorem~1.1}]{ZZYL}}]
Let \(H\not\equiv0\) be meromorphic in \(\CC\). Let \(k\ge1\) and
let \(n_0,\ldots,n_k\) be nonnegative integers with \(n_0n_k>0\).
Then equation \eqref{eq:mono} has only finitely many distinct
meromorphic solutions in \(\CC\).
\end{tha}

If \(H\) has a period \(c\ne0\), then all the functions \(f(z+nc)\),
\(n=0,1,\ldots\), solve the same equation. By Theorem A two of them
coincide. Thus a positive integral multiple of \(c\) is a period of \(f\).

Jeddi \cite[Theorem~1]{Jeddi} proved the following periodicity result.
Let \(Q\) be a nonconstant complex polynomial and let \(k\ge1\) be
an integer. Suppose that \(f\) is a nonpolynomial meromorphic function
in \(\CC\). If \(Q(f)f^{(k)}\) has period \(c\ne0\), then \(f\) has
period \(qc\) for some positive integer \(q\).

We now consider the number of meromorphic solutions of
\(Q(f)f^{(k)}=H(z)\). If \(Q(X)=a(X-b)^d\), Theorem A applies
to \(f-b\). We allow \(Q\) to have several distinct zeros.
More generally, we consider the equation
\begin{equation}\label{eq:product}
               \prod_{j=0}^{k}P_j(f^{(j)})=H(z),\qquad f^{(0)}=f.
\end{equation}
Our main result is the following.

\begin{theorem}\label{thm:main}
Let \(H\not\equiv0\) be meromorphic in \(\CC\) and let \(k\ge1\).
Let \(P_0,\ldots,P_k\in\CC[X]\setminus\{0\}\), with
\(\deg P_0>0\) and \(\deg P_k>0\).
Then equation \eqref{eq:product} has only finitely many distinct
meromorphic solutions in \(\CC\).
\end{theorem}

Taking \(P_0=Q\), \(P_k(X)=X\) and all intermediate factors equal
to \(1\) gives the finiteness result for \(Q(f)f^{(k)}=H(z)\).
The translation argument above also applies to \eqref{eq:product}.

The factorization in \eqref{eq:product} matters. For instance,
\(f(f'-1)=ff'-f\) is covered by Theorem~\ref{thm:main}.
After expansion it contains the term \(ff'\).
What matters is that each irreducible factor depends on just one
variable. If we allow a factor to depend on several variables,
finiteness can fail even for a fixed nonzero right hand side.

\begin{example}
For \(c\in\CC\setminus\{0\}\), put
\(f_c=(ce^z+c^{-1}e^{-z})/2\). Then
\[
         f_c+f_c'=ce^z,\qquad f_c-f_c'=c^{-1}e^{-z}.
\]
Thus \((f+f')(f-f')=1\) has infinitely many distinct entire solutions.
\end{example}

\begin{example}
Let \(f_c=c+c^{-1}e^z\), where \(c\ne0\). Then \(f_c'=f_c''=c^{-1}e^z\)
and
\[
                  f_cf_c''-(f_c')^2=e^z.
\]
Here the polynomial \(X_0X_2-X_1^2\) is irreducible. It is linear
in \(X_2\), and its two coefficients are relatively prime.
\end{example}

\begin{example}
A common pole with a fixed principal part does not suffice either.
Take \(f_c=1/z+cz\), \(c\in\CC\). Since
\(f_c^2=z^{-2}+2c+c^2z^2\), we have
\[
 f_cf_c'''+3f_c'f_c''=\tfrac12(f_c^2)'''=-12z^{-5},
 \qquad f_c'''=-6z^{-4}.
\]
Thus \((ff'''+3f'f'')f'''=72z^{-9}\) has infinitely many distinct
meromorphic solutions.
\end{example}

\begin{example}
There can also be infinitely many common poles. Let \(u=\wp(z;0,1)\)
be the Weierstrass function with \((u')^2=4u^3-1\).
Then \(u''=6u^2,\ u'''=12uu'\) and
\(u^{(4)}=120u^3-12,\ u^{(5)}=360u^2u'\).
Put
\[
                 P[f]=ff^{(4)}-f'f'''-2(f'')^2.
\]
Direct substitution gives
\begin{align*}
 P[u]&=120u^4-12u-12u(4u^3-1)-72u^4=0,\\
 P[u']&=72u^2(4u^3-1)-6u^2(120u^3-12)=-432u^5.
\end{align*}
The coefficient of \(c\) in \(P[u'+cu]\) is \((P[u])'\).
Hence \(f_c=u'+cu\), \(c\in\CC\), all satisfy \(P[f_c]=-432u^5\).
At every pole of \(u\), each \(f_c\) has a pole of order three.
\end{example}

We briefly describe the proof. Suppose that there are infinitely
many distinct solutions. For \(k=1\) we compare their Taylor and
Laurent expansions. These give bounds for the orders of determinants
formed from the solutions. Jensen's formula then gives a contradiction.

For \(k\ge2\) we first obtain an equation of lower order on an
infinite subfamily. We keep this subfamily fixed. If several
solutions are close on suitable disks, rescaling gives a nonconstant
local solution of an autonomous equation. Section~\ref{sec:orbit}
excludes this possibility. In the remaining case
the solutions have infinitely many poles of bounded multiplicity.
We use one determinant for all the multiplicities and apply Jensen's
formula once more.

We use the standard notation of Nevanlinna theory
\cite{Hayman,Laine}. In particular, \(\bar N\) counts each point
only once. We write \(C_j^i=j!/(i!(j-i)!)\) for \(0\le i\le j\).

\section{Preliminary estimates and the choice of solutions}\label{sec:pre}

Put
\[
 d_j=\deg P_j,\qquad D=\sum_{j=0}^k d_j,\qquad W=\sum_{j=1}^k jd_j .
\]
Divide each \(P_j\) by its leading coefficient. Divide \(H\) by the
product of these coefficients. Translate \(f\) by a constant so that the
coefficient of \(X^{d_0-1}\) in \(P_0\) is zero. This leaves all
positive order derivatives unchanged. We keep the notation of
\eqref{eq:product}.

\step{Common poles.}
Write \((s)_{\underline j}=s(s-1)\cdots(s-j+1)\), with value \(1\)
for \(j=0\). Every pole of \(H\) is a pole of every solution.
Conversely, if \(f=c_f t^{-m}+\cdots\), where \(t=z-a\) and \(m>0\),
then
\begin{equation}\label{eq:poles}
 H=c_f^D\prod_{j=0}^k\bigl((-m)_{\underline j}\bigr)^{d_j}
             t^{-Dm-W}(1+O(t)).
\end{equation}
Thus all solutions have the same pole order \(m\) at \(a\), and
there are at most \(D\) possible leading coefficients.

Let \(g\) be a second solution. Put \(C=c_g/c_f\), so \(C^D=1\).
If \(g/C-f=u t^l+\cdots\), with \(u\ne0\), then \(l>-m\).
For \(C=1\), divide the equations for \(g\) and \(f\) and compare
the coefficient of \(t^{m+l}\). The relative change of the \(j\)-th
factor at this order is
\(d_j(u/c_f)(l)_{\underline j}/(-m)_{\underline j}\).
Hence
\begin{equation}\label{eq:poleindex}
                \sum_{j=0}^k d_j
                \frac{(l)_{\underline j}}{(-m)_{\underline j}}=0 .
\end{equation}
For \(C\ne1\) the same comparison applies if \(l\le0\).
Indeed the lower terms of \(P_0\) enter only at relative order
\(2m\) or later. Those of \(P_j\) for \(j>0\) enter no earlier
than \(m+j\). For \(l\le0\) all terms in \eqref{eq:poleindex} are
nonnegative and the first is positive. Thus \(g/C-f=O(t)\).
Its derivatives are holomorphic, so for \(j\ge1\) the relative
error in \(g^{(j)}/C\) is \(O(t^{m+j})\). With the same bounds
for the lower terms we obtain
\begin{equation}\label{eq:principal}
 g/C-f=O(t),\qquad
 \frac{P_j(g^{(j)})}{P_j(f^{(j)})}
 =C^{d_j}(1+O(t^{m+1}))\quad(0\le j\le k).
\end{equation}

\step{Growth and comparison of two solutions.}
Fix a root \(\alpha\) of \(P_0\), and put \(F=f-\alpha\).
If each factor is a power of \(F\) or of one of its derivatives,
Theorem A applies. Otherwise suppose we have infinitely many
solutions. Only finitely many can be rational. Indeed, a rational
solution requires rational \(H\). The poles of \(F\) are fixed
by \eqref{eq:poles}, and its zeros occur only at zeros of \(H\)
with at most their multiplicities. For rational \(H\) this leaves
finitely many divisors in \(\CC\). For each divisor write
\(F=cF_0\) with \(F_0\) fixed. Substitution gives a polynomial
in \(c\) of degree at most \(D\) with constant term \(-H\ne0\).

For the transcendental solutions put
\[
 M_\alpha[f]=F^{d_0}\prod_{i=1}^k(f^{(i)})^{d_i},\qquad
 B_f=\bar N(R,1/F)+\bar N(R,f).
\]
Since \(f\) is transcendental, \(M_\alpha[f]\not\equiv0\).
By Theorem A applied to \(f-\alpha\), each value of \(M_\alpha\)
occurs for only finitely many solutions.

Take \(f,g\) with distinct monomials and put \(G=g-\alpha\),
\(T_f=T(R,f)\), \(T_g=T(R,g)\).
We call radii normal for a finite list of functions if they
avoid the exceptional sets of finite linear measure in the
logarithmic derivative estimates \cite[Theorem~2.3.3 and
Corollary~2.3.4]{Laine}, \cite[p.~44]{Steinmetz}.
On these radii \(U_i=F^{(i)}/F\) has proximity \(o(T_f)\).
Its poles have order at most \(i\) at zeros and poles of \(F\).
Hence \(T(R,U_i)\le iB_f+o(T_f)\), and similarly for \(G\).
Thus fixed rational expressions in these quotients have
characteristic \(O(B_f+B_g)+o(T_f+T_g)\). They are closed
under differentiation since \(U_i'=U_{i+1}-U_1U_i\).

Put \(L=M_\alpha[f]-M_\alpha[g]\) and
write \(\ell_f=M_\alpha[f]'/M_\alpha[f]=\sum_{i=0}^k
d_i U_{i+1}/U_i\) with \(U_0=1\). Define \(\ell_g\) likewise.
Subtracting the equations cancels \(H\). On writing \(F^{(i)}=FU_i\)
and similarly for \(G\), we can express \(L,L'\) as polynomials
of degree at most \(D-1\) in \(F,G\) with these coefficients.
We get such expressions for both monomials from
\[
 M_\alpha[f]=\frac{L'-\ell_g L}{\ell_f-\ell_g}
 \quad(\ell_f\ne\ell_g),\qquad M_\alpha[g]=M_\alpha[f]-L .
\]
If \(\ell_f=\ell_g\), their ratio is a constant \(c\ne1\) and
\(M_\alpha[f]=cL/(c-1)\). Division by \(\prod_{i=1}^k U_i^{d_i}\)
and its analogue for \(G\) gives such expressions for \(F^D,G^D\).
For \(S=\max(1,|F|,|G|)>1\) we get \(S^D\le S^{D-1}\sum|b|\)
over both lists of coefficients. Thus \(S\le1+\sum|b|\).
The pole order of either function is at most the largest pole
order among the \(b\). Taking means and counting poles gives
\[
 T_f+T_g\le2\sum T(R,b)+O(1)\le C(B_f+B_g)+o(T_f+T_g).
\]
Here \(C\) depends only on the polynomials.

Write \(T=T(R,H)\) and \(Z=\bar N(R,1/H)+\bar N(R,H)\).
Since \(B_f,B_g\le Z\), rational \(H\) would give
\(T_f+T_g=O(\log R)\) on normal radii, which is impossible.
Now every solution is transcendental. Each has a partner as
above, so \(T_f=O(Z)=O(T)\) by the first main theorem.
By \eqref{eq:poles}, \(N(R,H)=DN(R,f)+W\bar N(R,H)\).
The logarithmic derivative lemma gives
\(m(R,f^{(i)})\le m(R,f)+o(T_f)\). Hence
\[
 T\le D T_f+W\bar N(R,H)+o(T)\le (D+W)T_f+o(T).
\]
Thus on large normal radii for the functions and their partners,
\begin{align}
 \frac{T}{D+W}+o(T)&\le T_f\le C_1 T,\qquad Z\ge c_*T ,
       \label{eq:growth}\\
 B_f+B_g&\ge\epsilon T\qquad(M_\alpha[f]\ne M_\alpha[g]).
       \label{eq:pair}
\end{align}
The positive constants are independent of the chosen solutions.

\step{Choice of an infinite subfamily.}
Choose infinitely many solutions with pairwise distinct
\(M_\alpha[f]\). Put \(K=\mathcal M(\CC)\). Among nonzero
polynomials \(R(Y_0,\ldots,Y_r)\) over \(K\) vanishing on
infinitely many of these solutions, minimize first \(r\), then
\(\deg_{Y_r}R\). By distinctness and \eqref{eq:product}, \(1\le r\le k\).
Take \(R\) irreducible and keep a countably infinite set of
these solutions. If \(Q\in K[Y_0,\ldots,Y_r]\) vanishes on
infinitely many of them, divide by \(R\) in \(Y_r\). Clearing
denominators gives \(AQ=BR+E\), with \(A\ne0\) independent of
\(Y_r\) and \(\deg_{Y_r} E<\deg_{Y_r}R\). Since \(E\) vanishes
on the same rows, minimality gives \(E=0\). Since \(R\nmid A\), we get \(R\mid Q\).

Thus the partial derivative \(R_r\) vanishes on only finitely
many rows. Discard them. Denote the remaining family
by \(\mathcal F\) and put \(y_i=(f^{(i)})_{f\in\mathcal F}\).
Differentiating \(R(y_0,\ldots,y_r)=0\) gives
\[
 y_{r+1}=-\frac{R_z+\sum_{i<r}R_i y_{i+1}}{R_r},
\]
where \(R_i\) is the partial derivative in the variable \(y_i\)
and \(R_z\) acts on the coefficients. Repetition expresses all higher derivatives with denominators that are powers
of \(R_r\). Thus any polynomial relation among the columns holding
on infinitely many rows holds on all of them.
Identifying columns that agree off finitely many rows, we obtain
the differential field \(F=K(y_0,\ldots,y_r)\) of transcendence
degree \(r\). Indeed, each nonzero polynomial column is invertible
off finitely many rows.

For \(h\) columns independent over \(K\), omit the finitely many
rows where a denominator vanishes identically. The remaining rows
span \(K^h\), since otherwise a nonzero linear form would annihilate
all of them. Thus some \(h\) rows give a nonzero determinant.

\section{The first-order equation}\label{sec:first}

\begin{pro}\label{pr:first}
Theorem~\ref{thm:main} holds for $k=1$.
\end{pro}

\begin{proof}
Suppose there are infinitely many solutions. By Section~\ref{sec:pre}
\(H\) is transcendental. Let \(g\) be the greatest common divisor
of all root multiplicities of \(P_0,P_1\). Take their monic \(g\)th
roots \(P,Q\). The products \(P(f)Q(f')\) give at most \(g\)
meromorphic roots of \(H\). One occurs infinitely often and is
again transcendental. Denoting it by \(H\), we have
\begin{equation}\label{fo:product}
 P(f)Q(f')=H,\qquad
 P(X)=\prod_\alpha(X-\alpha)^{e_\alpha},\quad
 Q(Y)=\prod_\beta(Y-\beta)^{s_\beta},
\end{equation}
with combined greatest common divisor one. Put \(p=\deg P\),
\(q=\deg Q,\ D=p+q\). Let \(a_0,r\) count the distinct roots of
\(P,Q\), respectively. Write \(y_i=f_i'\) for distinct solutions.
Use \eqref{eq:growth} for this reduced equation. Take common
normal radii, fixing all rows and derivative orders before
\(R\to\infty\). Constants in the main bounds depend only on \(P,Q\).

\step{Local comparisons.}
At a point $a$ write $t=z-a$. First let $a$ be a zero of $H$ of
order $h$ and put $H_h=[t^h]H$. All solutions are holomorphic there.
Fix a root $\alpha$ of $P$ and put $e=e_\alpha$ and
$A_\alpha=[X^e]P(\alpha+X)$. Among the rows with $f_i(a)=\alpha$,
all but a bounded number satisfy
\begin{equation}\label{fo:slope}
\begin{gathered}
 f_i=\alpha+ct+O(t^2),\qquad cQ(c)\ne0,\qquad h=e,\\
 H_h=A_\alpha c^eQ(c),\qquad eQ(c)+\ell cQ'(c)=0
 \quad(\ell\in\ZZ,\ \ell\ge2).
\end{gathered}
\end{equation}
Indeed, for \(f_i-\alpha=u t^d+\cdots\), \(d\ge2\), put \(v=\ord_0 Q\).
Then \(h=ed+v(d-1)\) and \(H_h=A_\alpha[Y^v]Q(Y)d^v u^{e+v}\)
fix \(d,u^{e+v}\). Two rows with the same \(u\) first differing
at order \(j>d\) would give \(e+vj/d=0\) by comparing relative
changes at order \(j-d\). If \(c\ne0\) is a root of \(Q\) of
multiplicity \(s\), \(y_i-c\) has order \(d=(h-e)/s\) and at
most \(s\) possible leading coefficients. Two rows agreeing in
this coefficient first differ at order \(j>d+1\). The relative
changes in \(P,Q\) then have different orders \(j-1,j-1-d\),
again impossible.

For \(cQ(c)\ne0\) the leading equation in \eqref{fo:slope} gives
at most \(e+q\) choices of \(c\). If two rows of slope \(c\)
differ by \(u t^\ell+\cdots\), the product difference at degree
\(e+\ell-1\) is \(A_\alpha c^{e-1}u(eQ(c)+\ell cQ'(c))\).
Thus apart from singleton groups, \eqref{fo:slope} holds and
\(\ell\) is the exact order of contact within each group.

At a pole of common order \(m\), group rows by leading coefficient.
Within each of at most \(D\) groups \eqref{eq:poleindex} gives
\begin{equation}\label{fo:contact}
 \ord_a(f_i-f_j)=pm/q,\qquad \ord_a(t^mf_i-t^mf_j)=mD/q .
\end{equation}

\step{A determinant for all \(Q\).}
We first check irreducibility over \(K\) of
\begin{equation}\label{fo:curve}
                            P(x)Q(y)=H .
\end{equation}
Let \(G\) be a factor of \(P(x)Q(y)-H\) of degrees \(m,n\) in
\(x,y\). Fix a general \(z\). As \(x\to\alpha\), all \(n\) roots
satisfy \(|y|\asymp |x-\alpha|^{-e_\alpha/q}\).
Since \(G(\alpha,0)\ne0\), their product gives
\(\ord_\alpha [y^n]G=ne_\alpha/q\). Summing gives \(m\ge np/q\).
Interchanging \(x,y\) gives \(n\ge mq/p\) and \(ms_\beta/p\in\ZZ\).
Thus \(m/p=n/q\), and its product with each root multiplicity
is integral. Coprimality gives \(m/p=0\) or \(1\).
By Section~\ref{sec:pre} we can therefore select rows for any
independent rational functions on \eqref{fo:curve}.
Differentiate the coefficients in $K$ as usual and set
\begin{equation}\label{fo:derivation}
 \partial x=y,\qquad
 \partial y=\frac{Q(y)}{Q'(y)}
 \left(\frac{H'}H-y\frac{P'(x)}{P(x)}\right).
\end{equation}
This respects \eqref{fo:curve}. For $n\ge0$ put $Y_n=\partial^n y$.
On any solution $Q'(f_i')\not\equiv0$ since $H$ is transcendental.
Differentiation thus gives $Y_n(f_i,f_i')=f_i^{(n+1)}$.

Let $\Gamma$ consist of the zeros $\gamma$ of $Q'$ with
$Q(\gamma)\ne0$. Set $u=\#\Gamma$ and $b_\gamma=\ord_\gamma Q'$.
Since \(\sum_\gamma b_\gamma=q-1-\sum_\beta(s_\beta-1)=r-1\),
we have \(u\ge1\) if \(r\ge2\). Put
\(d=\sum_\gamma(b_\gamma+1)=r-1+u\) and \(M=d+q\).
For each \(1\le l\le n\) take the columns
\begin{equation}\label{fo:columns}
 x^i y^j Y_l,\qquad
 \begin{cases}
  0\le i<p & (0\le j<d\ \text{or}\ j=M),\\
  0\le i<a_0 & (d\le j<M).
 \end{cases}
\end{equation}
There are \(\Lambda=p(d+1)+a_0q\) columns for each \(l\).

Suppose these columns are dependent. Write a relation in the form
\[
 \sum_{l=1}^N A_l(x,y)Y_l=0,\qquad
 A_N=\sum_{j=0}^M a_j(x)y^j\ne0 .
\]
Fix a root \(\alpha\) of multiplicity \(e\), and put
\(s=x-\alpha,\ w=1/y,\ \delta=sw\partial\). Then
\[
 \delta s=s,\qquad
 \frac{\delta w}{w}=w\frac{Q(y)}{Q'(y)}
       \left(s\frac{P'(x)}{P(x)}-sw\frac{H'}H\right).
\]
The last expression is regular at the origin with value \(e/q\).
Put \(B_l=w(sw)^lY_l\). Since \(B_0=1\) and
\[
 B_{l+1}=\delta B_l-\left(l+(l+1)\frac{\delta w}{w}\right)B_l,
\]
each \(B_l\) is regular and nonzero at the origin. Indeed,
\(\delta\) acts on coefficients as \(sw\,\dd/\dd z\), so
\(\delta B_l\) vanishes there.

Multiply by \(w^M/Y_N\). Since \(Y_l/Y_N=(sw)^{N-l}B_l/B_N\),
clearing denominators gives \(B w^M A_N(x,1/w)=swU\) on the
curve, with \(B,U\) polynomials and \(B(\alpha,0)\ne0\).
The difference is divisible by \(P(x)w^qQ(1/w)-Hw^q\) by
irreducibility. Setting \(w=0\) gives \((x-\alpha)^e\mid a_M\)
for every \(\alpha\), so \(a_M=0\) by degree. We can now
cancel \(w\) since it does not divide the curve equation.
Setting \(x=\alpha\) gives \(w^q\mid w^{M-1}A_N(\alpha,1/w)\).
Thus \(a_d,\ldots,a_{M-1}\) vanish at every \(\alpha\) and
are zero by \eqref{fo:columns}.

For \(\gamma\in\Gamma\) the equation \(P(\xi)=H/Q(\gamma)\)
has \(p\) distinct holomorphic roots on a small disk about a
general point. None has \(\xi'\equiv\gamma\), as \(H\) is
transcendental. With \(v=y-\gamma\), we have
\(x=\xi+O(v^{b_\gamma+1})\), since \(P'(\xi)\ne0\) and
\(Q(\gamma+v)-Q(\gamma)=O(v^{b_\gamma+1})\). The parenthesis
in \eqref{fo:derivation} at \(v=0\) is
\((\xi'-\gamma)P'(\xi)/P(\xi)\ne0\) at general points.
Thus \(\partial v\) has pole order \(b_\gamma\). Each application
of \(\partial=\partial_z+(\partial v)\partial_v\) increases a
positive pole order by \(b_\gamma+1\). Hence
\(\ord_v Y_l=1-l(b_\gamma+1)\) for \(l\ge1\).
Dividing the relation by \(Y_N\) gives
\(A_N(\xi,\gamma+v)=O(v^{b_\gamma+1})\) for all \(p\) roots.
As \(\deg_x A_N<p\), each \((y-\gamma)^{b_\gamma+1}\) divides
\(A_N\). Their product has degree \(d\), whereas all remaining
powers of \(y\) have degree below \(d\). This proves independence.
Choose \(L=n\Lambda\) solution rows with determinant
\(\Delta\not\equiv0\). Its only possible poles are poles of \(H\).

\step{One order estimate at poles and zeros.}
Write each column of a holomorphic determinant
\(\widetilde\Delta\) of size \(L\) as a sum of terms \(t^j v(t)\)
with \(j\ge0\) and \(v\) holomorphic. If the vectors through
index \(j\) span a space of dimension at most \(A+\kappa j\)
over the meromorphic germs, then
\begin{equation}\label{fo:rank}
             \ord_a\widetilde\Delta\ge
             \frac{\max(L-A,0)^2}{2\kappa}\qquad(\kappa>0).
\end{equation}
Indeed, by multilinearity a nonzero term has \(i\)-th smallest
index at least \(\max(i-A,0)/\kappa\). Sum over \(i\).
It suffices to work to each finite order. We may add rank
bounds for disjoint groups of rows.

Put \(E=t\,\dd/\dd t\). At poles take \(X=t^mf,\ Y=t^{m+1}y\).
For \eqref{fo:slope} take \(X=(f-\alpha)/t,\ Y=y\) and put
\(m=-1\). In both cases \(Y=EX-mX\). After removing the leading power
of \(t\), the equations at zero are respectively
\[
 X^pY^q=[t^{-Dm-q}]H,\qquad A_\alpha X^eQ(Y)=H_e.
\]
In each group with fixed leading term the derivative in \(Y\)
is nonzero, since \(XY\ne0\) at a pole and \(Q'(c)\ne0\)
in \eqref{fo:slope}. Thus \(Y\) is analytic in \(t,X\), as are its Euler
derivatives since \(EX=Y+mX\). In particular this holds for
\(t^{m+1+l}y^{(l)}=(E-m-1)_{\underline l}Y\).
If \(X-X_*\) has order \(\rho\) relative to a fixed row, the
Taylor expansion about \(X_*\) gives rank at most \(1+j/\rho\)
through index \(j\). Each power \((X-X_*)^i\) gives one vector
starting at index \(i\rho\).

At a pole multiply column \((i,j,l)\) by \(t^{mi+(m+1)j+m+1+l}\).
By \eqref{fo:contact}, \(\rho=mD/q\) within each of at most \(D\)
groups. Counting singletons once gives total rank at most \(D+qj/m\).
After subtracting the column powers, \eqref{fo:rank} gives
\[
 \ord_a\Delta\ge\frac{m(L-D)^2}{2q}-\frac{L(n+1)}2-O(mL).
\]
Indeed \(i,j\) are bounded and each \(l\) occurs \(\Lambda\) times.
After division by \(mnL\) the lower bound is at least
\(\Lambda/(2q)-1/2-O(1/n)>0\) uniformly in \(m\).
Hence \(\Delta\) is entire for large \(n\).

At a zero of \(H\) multiply column \((i,j,l)\) by \(t^l\).
Each group in \eqref{fo:slope} contributes at most \(1+j/(\ell-1)\),
since \(\rho=\ell-1\). The discarded rows add only \(O(1)\).

Group the remaining rows by \(y(a)=\beta\). Since \(P(f(a))\ne0\),
\(s=s_\beta\) divides \(h\). Take a local coordinate \(v\) at
\(\beta\) with \(v^s=Q(y)\), by taking an \(s\)th root of the unit.
For \(X_\alpha=t/(f-\alpha)\) we have
\[
 EX_\alpha=X_\alpha-yX_\alpha^2,\qquad
 sEv=v\left(tH'/H-y\sum_\alpha e_\alpha X_\alpha\right).
\]
Hence \(f^iy^j(E)_{\underline l}y\) is \(f^i\) times a convergent
power series in \(t,X_\alpha,v\), since \(y\) is analytic in \(v\).
Here \(X^\nu=\prod_\alpha X_\alpha^{\nu_\alpha}\).
A term \(X^\nu v^{bs+i_0}\), \(0\le i_0<s\), starts at
\(|\nu|+bh+i_0h/s\). Replace \(v^{bs}\) by \(H^b/P(f)^b\).
Through index \(J\), the pole order of the rational factor in
\(f\) at \(\alpha\) is at most
\(\nu_\alpha+be_\alpha\le J\max(1,e_\alpha/h)\).
For fixed \(\beta,i_0\), remove the common row factor
\((v/t^{h/s})^{i_0}\). The rational factors through index \(J\)
have common denominator
\[
           \prod_\alpha(f-\alpha)^{\lfloor J\max(1,e_\alpha/h)\rfloor}.
\]
Since \(i<p\), the numerator degree is at most \(p-1\) plus
the denominator degree. Counting powers of \(f\) thus gives
at most \(p+J\sum_\alpha\max(1,e_\alpha/h)\) vectors.
Summing over \(i_0,\beta\) gives, with \(J=j\),
\begin{equation}\label{fo:regular}
 qp+j\sum_\alpha\sum_{s_\beta\mid h}s_\beta\max(1,e_\alpha/h).
\end{equation}

\step{The total rank.}
For each \(\alpha\) add to its coefficient of \(j\) in
\eqref{fo:regular} the sum of \(1/(\ell-1)\) over the slopes
in \eqref{fo:slope} present at \(\alpha\).
If \(e\ne h\), there are no such slopes. Since \(s_\beta\le h\)
in the sum, the bound is
\(\sum_\beta\max(s_\beta,e)\le q+r(e-1)\).
Let \(e=h\). Put \(B=H_h/A_\alpha\) and \(F(Y)=Y^eQ(Y)-B\).
At a slope in \eqref{fo:slope},
\(cF'(c)=eB(1-1/\ell)\ne0\). There are at most \(e+q-1\)
such slopes. Otherwise \(B/(YF(Y))\) has residue
\(\ell/(e(\ell-1))>1/e\) at each of the \(e+q\) roots.
Their sum must be one since the residues at zero and infinity
are \(-1\) and \(0\), a contradiction.
At most \(r\) slopes have \(\ell=2\), since dividing
\(eQ+2YQ'\) by \(\gcd(Q,Q')\) gives degree \(r\).
The others contribute at most \(1/2\) each. Adding
\eqref{fo:regular} gives at most
\[
 \min(q,er)+\frac{e+q-1+r}{2}
 =q+er-\frac{|q-er|+(e-1)(r-1)}2 .
\]
Since \(\Lambda=\sum_\alpha(q+e_\alpha(r+u))\), a total above
\(\Lambda-1/2\) requires \(u=0,\ r=1\) and \(e=h=q\) for every
\(\alpha\). Coprimality gives \(e=q=1\). To exceed the bound,
each \(\alpha\) must then have a slope with \(\ell=2\).
Writing \(Q(Y)=Y-b\), we get \(c=b/3\ne0\) and
\(H'(a)=P'(\alpha)c(c-b)\). Thus \(P'\) takes one nonzero
value at all \(p\) simple roots, so \(p=1\).

At all other zeros take \(A=O(1)\), \(\kappa=\Lambda-1/2\)
in \eqref{fo:rank}. Removing the column powers gives
\[
 \frac{\ord_a\Delta}{nL}\ge
 \frac{(L-A)^2}{(2\Lambda-1)nL}-\frac{n+1}{2n}
 =\frac1{4\Lambda-2}+O(1/n).
\]

\step{Jensen's formula.}
Each entry in row \(\nu\) is \(f_\nu^i(f_\nu')^j f_\nu^{(l+1)}\).
After division of each derivative by \(f_\nu\), at most \(p+M+1\)
powers of \(f_\nu\) remain. Thus for fixed \(n\) the determinant
expansion and the logarithmic derivative lemma give
\[
 N(R,1/\Delta)\le m(R,\Delta)+O(1)
 \le (p+M+1)\sum_\nu m(R,f_\nu)+o_R(T).
\]
By \eqref{eq:growth} the right side is \(O(LT)+o_R(T)\).
The lower bounds for \(\ord_a\Delta\) now give \(O(T/n)+o_R(T)\)
for the reduced count of poles and nonexceptional zeros of \(H\).
Since \(Z\ge c_*T\), only the linear factors remain. By our
normalization \(P(X)=X\), so \(H=f(f'-b)\), \(b\ne0\), and \(L=2n\).

Put \(c=b/3\). Subtraction gives
\(b=f_i'+f_j(f_i'-f_j')/(f_i-f_j)\).
Let \(G\) be the maximum of \(1\) and the moduli of the logarithmic
derivatives of all \(f_i\) and \(f_i-f_j\), \(i\ne j\).
At most one \(|f_i|\) can be below \(|c|/G\). For that row
\(|f_i'|<|c|\), so \(1/|f_i|\le 2|b|/|H|\). Since
the mean of \(\log G\) is \(o_R(T)\), the first main theorem \cite[p.~36]{Steinmetz}
gives \(\sum_i m(R,1/f_i)\le T+o_R(T)\).

Put \(W_i=(f_i'-c)/f_i\). Then \(\sum_i m(R,W_i)\le T+o_R(T)\).
At an exceptional zero, \(H'(a)=-2c^2\) gives slope \(c\) or
\(2c\) for a vanishing row. Only \(2c\) gives a pole of \(W_i\),
which is simple. Two such rows would require
\(Q(2c)+2\ell cQ'(2c)=(2\ell-1)c=0\) by \eqref{fo:slope}.
At a multiple zero of order \(h\) only \(O(1)\) rows vanish,
each to order at most \(h\). Together these zeros contribute
\(O(N(R,1/H))\) to the total pole count. At the remaining simple
zeros and common poles each \(W_i\) has at most a simple pole.
Their reduced count is \(O(T/n)+o_R(T)\). Hence
\[
 \sum_i T(R,W_i)=O((1+L/n)T)+o_R(T)=O(T)+o_R(T).
\]
On common normal radii for all \(W_i\), choose the two smallest
terms, say \(i,j\). Each is at most the sum divided by \(L-1\).
Put \(g=f_i/f_j\).
Using \(H=W_if_i^2-2cf_i\) and \(H'=f_i'(f_i'-3c)+f_if_i''\)
for both rows gives
\[
 W_i'+2W_i^2=\frac{H'+2c^2}{f_i^2},\qquad
 g^2=\frac{W_j'+2W_j^2}{W_i'+2W_i^2},\qquad
 f_j=\frac{2c(g-1)}{g^2W_i-W_j} .
\]
Here \(H'+2c^2\not\equiv0\) and \(g\not\equiv1\).
On common normal radii the logarithmic derivative lemma gives
\(T(R,W_i')\le2T(R,W_i)+o_R(T)\), and likewise for \(j\).
Thus \(T(R,g)\) and then \(T(R,f_j)\) are \(O(T/n)+o_R(T)\),
contrary to \eqref{eq:growth} for large \(n\).
\end{proof}

\section{The first descent}\label{sec:descent}

Let \(k\ge2\). Keep \(F,K,y_i,r,\alpha\) and the normalization of
Section~\ref{sec:pre}. Since \(H\) is transcendental, no solution
is a polynomial.

\step{One determinant for the two descents.}
We use \(j=r=k\) here and \(j=r=k-1\ge2\) in Section~\ref{sec:extra}.
Put \(U_i=y_i/(y_0-\alpha)\) for \(1\le i\le k\).
Take \(b_0=k-1\) if \(d_{k-1}>0\), and \(b_0=0\) otherwise.
Put \(V=(P_{b_0}(y_{b_0}))'/P_{b_0}(y_{b_0})\).
We can choose \(j-1\) of the \(U_i\), denoted by \(\mathcal Q\),
algebraically independent with \(V\) over \(K\). Indeed,
\(P_0(\alpha+X)\prod_{i=1}^k P_i(XU_i)=H\) makes \(X=y_0-\alpha\)
algebraic over \(K(U_1,\ldots,U_k)\) since \(H\ne0\).
For \(b_0=0\), \(V\) is transcendental since \(y_0,y_1\) are
independent. Complete \(V\) to a transcendence basis with the \(U_i\).
For \(b_0=k-1\) we have \(j=k\). Replace \(XU_k\) in the equation
by \(VP_{b_0}(XU_{b_0})/P_{b_0}'(XU_{b_0})\). This grows linearly in \(X\)
at infinity, so the left side still has a pole there. Hence
\(X\) is algebraic over \(K(U_1,\ldots,U_{k-1},V)\), giving
the required independence.

For large \(n\) put \(n_1=\lfloor n/\log(2n)\rfloor\).
By Section~\ref{sec:pre} the columns
\begin{equation}\label{de:columns}
 \mathcal Q^\nu V^p,\qquad |\nu|\le n_1,\quad 0\le p\le n
\end{equation}
give a nonzero determinant \(\Delta\) on
\(h=(n+1)\comb{n_1+j-1}{j-1}\) rows with distinct \(M_\alpha[f_i]\).

At a zero \(a\) of \(H\) put \(t=z-a\). Say a row has a hit at
order \(q\) if \(P_q(f^{(q)}(a))=0\). Retain rows with a hit
at order zero or \(b_0\).
All entries on the other rows are holomorphic. On retained rows
the pole orders are at most \(kn_1+n\le2n\). We call the rank
over \(\CC(t)\) of the matrix obtained by keeping only powers
\(t^i\) with \(i<n_1\) its truncated rank.

\begin{lemma}\label{de:count}
For all sufficiently large \(n\) the following bounds cannot
hold uniformly outside finitely many zeros of \(H\). The retained
rows split into two groups, possibly empty, with truncated ranks
\(O((n\log(2n))^{j-1})\) and \(O(n_1^j)\), respectively.
On the second group the pole orders are at most \(n_1\).
\end{lemma}

\begin{proof}
For fixed rows and \(n\), the logarithmic derivative lemma and
\eqref{eq:growth} give \(m(R,\Delta)=o_R(T)\).
At a common pole of order \(m\), logarithmic differentiation
of \eqref{eq:principal} gives \(V(g)-V(f)=O((z-a)^m)\).
Translate \(V\) by \(-V(f_1)\) in \eqref{de:columns}. This triangular
column operation preserves \(\Delta\). The mean of \(p\) is \(n/2\),
so \(\ord_a\Delta\ge h(mn/2-kn_1)\ge mhn_1\) for large \(n\).

Let the two ranks at a zero of \(H\) be \(\theta_1,\theta_2\),
and let \(s_a\) count all retained rows. Split each retained row
into its truncation and a remainder of order at least \(n_1\).
By multilinearity, a nonzero term uses at most \(\theta_i\)
truncations from group \(i\). Therefore
\[
 \ord_a\Delta\ge n_1s_a-(2n+n_1)\theta_1-2n_1\theta_2
               =n_1(s_a-o(h)).
\]
Indeed, the error divided by \(n_1h\) is
\(O((\log(2n))^{2j-1}/n+n_1/n)=o(1)\).

There are no other poles. For fixed \(n\) the finite exceptions
contribute \(O_n(\log R)=o_R(T)\). Each row taking the value
\(\alpha\) is retained. Integrate these orders and use
\(N(R,1/\Delta)-N(R,\Delta)\le m(R,\Delta)+O(1)\) by Jensen's
formula. Division by \(n_1 h\) gives
\[
      \frac1h\sum_{\mu=1}^h B_{f_\mu}
       \le o_n(1)\bar N(R,1/H)+o_R(T).
\]
Summing \eqref{eq:pair} over unordered pairs bounds the left
side below by \(\epsilon T/2\). Fix large \(n\) and then let
\(R\) tend to infinity on common normal radii to get a contradiction.
\end{proof}

Write $f(a+t)=\sum_{i\ge0}c_i t^i$ and $x_i=i!c_i$.
For each hit at order $q$, let $e_q$ be the multiplicity of $x_q$
as a root of $P_q$ and let $h_q$ be the least $i>q$ with $c_i\ne0$.
Write $u=\ord_a H$ and $H_u=[t^u]H(a+t)$. Then
\begin{equation}\label{de:order}
 u=\sum_{q\ {\rm hit}} e_q(h_q-q).
\end{equation}
First fix the zero pattern of $c_0,\ldots,c_k$ and the hits
with their roots. There are boundedly many choices. All constants
in the rank estimates are uniform in $a$ and in the rows.

\step{Taylor coefficients.}
For a retained row put \(L=\max(k,\max h_q)\).
If \(L>k\), all \(h_q>k\) equal \(L\), so \eqref{de:order}
determines \(L\) from the pattern. Then \(x_k\) is a prescribed
root or zero and \(c_{k+1},\ldots,c_{L-1}\) vanish.
With \(a_q=[X^{e_q}]P_q(x_q+X)\) at a hit, the leading equation is
\begin{equation}\label{de:leading}
 H_u=\prod_{q\ {\rm hit}}a_q
       \big((h_q)_{\underline q}c_{h_q}\big)^{e_q}
       \prod_{q\ {\rm nonhit}}P_q(x_q).
\end{equation}
Put \(F(g)=\prod_q P_q(g^{(q)})/H\) and
\(A_q(g)=P_q'(g^{(q)})/P_q(g^{(q)})\). Omit zero terms and set
\begin{equation}\label{de:indicial}
 d=\max_q\{q-\ord_0 A_q(f)\},\qquad
 I(s)=\sum_q\big([t^{q-d}]A_q(f)\big)(s)_{\underline q}.
\end{equation}
The quantity maximized is \(h_q\) at a hit and at most \(q\)
otherwise. Thus \(\max h_q\le d\le L\). At least one coefficient
in the falling factorial basis is nonzero, so \(I\not\equiv0\)
and \(\deg I\le k\).

Fix \(d\) and put \(\ell=2L-d\). Refine the pattern as follows.
For \(q>d\) with \(P_q\) nonconstant there is no hit, and
\(\ord_0 A_q(f)\ge q-d>0\). Thus \(x_q\) is one of the finitely
many zeros of \(P_q'\). Fix it. If its multiplicity is \(\mu\),
then \(c_{q+i}=0\) for \(0<i<(q-d)/\mu\). Fix these entries too.
All added indices are at most \(2q-d\le\ell\).

\begin{lemma}\label{de:jets}
Among retained rows fix this refined pattern and \(d\).
Let \(S\) consist of the indices \(0\le s\le\ell+3n\) for
which \(c_s\) is not fixed by the pattern and \(I(s)=0\).
The rows with \(|S|\le b\) have truncated rank
\begin{equation}\label{de:rank}
                 \theta=O((n\log(2n))^b).
\end{equation}
For \(b>0\) one may replace the exponent by \(b-1\) if for
each \(S\) of size \(b\) the entries \(c_s\), \(s\in S\),
\(s\le\ell\), satisfy a nonzero polynomial equation of bounded
degree. The equation may depend on \(S\).
\end{lemma}

\begin{proof}
Omit all fixed entries. Only boundedly many indices remain
through \(\ell\). Indeed \(\ell\le2k\) if \(L=k\). Otherwise
\(d=\ell=L\) and only \(c_L\) is new after \(k\).
Give \(c_s\) weight \(\max(0,s-\ell)\), adding weights in products.
Let \(g=\sum c_i t^i\) with the unfixed entries variable.
For general entries the hit orders are unchanged, so \(F(g)=O(1)\).
Also \(\ord_0 A_q(g)\ge q-d\) for all \(q\), by the refinement
when \(q>d\). For every unfixed \(s\),
\[
 \partial_{c_s}F(g)=F(g)\sum_q A_q(g)(s)_{\underline q}t^{s-q}
                   =O(t^{s-d}).
\]
For each unfixed \(j\le\ell+3n\) outside \(S\), put
\(E_j=[t^{j-d}](F(g)-1)\). The derivative estimate shows that
\(E_j\) uses only entries through \(j\). Its degree is at most \(D\).
At a solution \(E_j=0\) and \(\partial_{c_j}E_j=I(j)\ne0\),
since \(F(f)=1\).

Factor the numerator of \(F\) into \(G=g^{(q)}-\gamma\) of orders
\(\lambda\) summing to \(u\), with \(q+\lambda\le L\).
Choosing \(c_s\) costs \(s-q-\lambda\ge s-L\) powers of \(t\)
in \(t^{-\lambda}G\). For \(v\ge2\) indices above \(\ell\) in
a term of \(E_j\), counted with repetition, we get
\(\sum_i(s_i-\ell)\le j-d-v(\ell-L)\le j-\ell\)
since \(\ell-d=2(\ell-L)\). For one such index use \(s\le j\).
Thus for \(j=\ell+i\), \(i>0\), the weight is at most \(i\).
In particular
\(E_j=A c_j+B\), where \(A\) uses only entries through \(\ell\),
\(B\) uses only entries before \(j\), and \(A(f)=I(j)\ne0\).

At index \(i\), both \(t^{-\lambda}G\) and
\(t^{h-\lambda}G^{(h)}\) use only \(c_s\) with \(s\le L+i\).
At a solution, form \(t^h G^{(h)}/G\) by multiplying the second
expression by the other normalized factors and dividing by
\(t^{-u}H\). Thus the coefficient has degree at most \(D\) and
weight at most \(i\). This applies to \(t^hU_h\) and \(tV\).
Multiplying \eqref{de:columns} by \(t^{2n}\) uses at most
\(n+n_1\) factors through index \(3n\). The truncations therefore
have degree \(O(n)\) and weight at most \(3n\).

Fix \(S\). Eliminate the unfixed \(c_j\) outside \(S\) with
\(j=\ell+i\), taking \(i=3n,\ldots,1\) in that order.
Substitution of \(-B/A\) preserves the weight bound. For
\(v=\lfloor3n/i\rfloor\), clear
denominators by replacing \(c_j^p\) by \((-B)^pA^{v-p}\)
for \(0\le p\le v\). This multiplies each row by \(A^v\ne0\)
and adds at most \(Dv\) to the degree. Summing over \(i\) gives
degree \(O(M)\), where \(M=n\log(2n)\).

Now fix the entries in \(S\). Vary only the remaining unfixed
entries \(c_j\) with \(j\le\ell\) in the resulting polynomial matrix.
Solve \(E_j=\epsilon c_j^{D+1}\) near each row for these entries.
They depend holomorphically on \(\epsilon\) near zero by the implicit
function theorem, since the Jacobian is triangular with diagonal \(I(j)\ne0\).
For \(\epsilon\ne0\), replacing \(c_j^{D+1}\) by \(E_j/\epsilon\)
lowers total degree and leaves all high indices unchanged.
Thus these boundedly many exponents can all be reduced to at
most \(D\). The rank bound passes to zero by continuity of minors.

Each remaining monomial contributes at most one to the rank.
Let \(S\) have \(l\) indices through \(\ell\) and \(p\) above \(\ell\).
Each low index has boundedly many choices and \(O(M)\) possible
exponents. At \(\ell+i\) the exponent is at most \(\lfloor3n/i\rfloor\).
Summing over all such \(S\) gives the rank bound
\[
 O(M^l)\left(\sum_{i=1}^{3n}(1+\lfloor3n/i\rfloor)\right)^p
       =O(M^{l+p})=O(M^b).
\]
An extra equation of degree \(e\) in the \(l\) low free entries
still holds, since they were fixed. For each choice of the other powers
take a degree bound \(N=O(M)\), \(N\ge e\). Multiplying polynomials
of degree at most \(N-e\) by the nonzero equation is injective
and gives zero on the rows. Hence these entries contribute at most
\(\comb{N+l}{l}-\comb{N-e+l}{l}=O(M^{l-1})\) independent
columns. This saves one factor \(M\).
\end{proof}

\begin{pro}\label{pr:descent}
For $k\ge2$ the selected infinite subfamily satisfies $r\le k-1$.
In particular a common nonzero polynomial relation over $K$ holds
among $f,\ldots,f^{(k-1)}$ on this subfamily.
\end{pro}

\begin{proof}
Suppose \(r=k\). In \eqref{de:columns} take \(j=k\).
Lemma~\ref{de:jets} suffices for \(|S|\le k-1\). Suppose
\(|S|=k\) and let \(m\) be the least order of a hit.
The \(k\) roots in \(S\) exhaust the roots of \(I\).
Since \(c_m\) is fixed, \(I(m)\ne0\). Terms of order below
\(m\) do not enter \(I\), as \(d\ge h_m>m\). Hence \(h_m=d\)
and \(0,\ldots,m-1\) are roots. Factoring \(I\) gives
\[
 \rho=\frac{I(m+1)}{(m+1)I(m)}
      =\prod_{\substack{s\in S\\s>m}}\left(1-\frac1{s-m}\right)
      \in[0,1).
\]
If \(d>m+1\), \eqref{de:indicial} gives \(\rho=1\) unless
there is a hit at \(m+1\) with \(h_{m+1}=d\). Then
\(\rho=1+e_{m+1}/((d-m)e_m)\). Both are impossible. Thus
\(d=h_m=m+1\), and there are no other hits.

If \(m>0\), retention forces \(m=k-1\). Then
\(S=\{0,\ldots,k-2,s\}\) with \(s\ge k\).
Divide \(I(s)=0\) by \((s)_{\underline{k-1}}\) to get
\[
 (s-k+1)x_kP'_k(x_k)+e_{k-1}P_k(x_k)=0 .
\]
The leading coefficient is \((s-k+1)d_k+e_{k-1}>0\). For fixed
\(S\) split the rows by the at most \(d_k\) values \(\xi=x_k\).
In each group \eqref{de:leading} gives
\[
 a_{k-1}\xi^{e_{k-1}}P_k(\xi)\prod_{q<k-1}P_q(x_q)-H_u=0 .
\]
This polynomial in the free entries is nonzero since \(0\in S\)
and we can set \(P_0(x_0)=0\). The split adds at most a factor
\(d_k\) to the rank bound for each \(S\).

If \(m=0\), all \(k\) roots are positive. For the leading
coefficient \(C\) of \(I\), comparison of the two top powers gives
\[
  [t^{k-2}]A_{k-1}(f)=C\left(\frac{k(k-1)}2-\sum_{s\in S}s\right)\ne0 .
\]
Thus \(b_0=k-1\). Since \(d=1\), \(\ord_0 A_{k-1}(f)\ge k-2\).
Hence \(V(f)(a)=x_k A_{k-1}(f)(a)\) is zero for \(k\ge3\).
For \(k=2\), \(P_2'(x_2)=0\) and \eqref{de:leading} gives
\(a_0x_1^{e_0}P_1(x_1)P_2(x_2)=H_{e_0}\).
Thus \(V(f)(a)\) takes boundedly many finite values independently
of \(S\), since there is no hit at \(k-1\).
Group the rows by this value \(v\) and expand \(V^p\) in powers
of \(V-v\). Since \(h_0=1\), all \(U_i\) have at most simple poles.
Thus \(\ord_a(\mathcal Q^\nu(V-v)^l)\ge l-n_1\), so only
\(l<2n_1\) enter the truncation. The pole orders are at most
\(n_1\) and the rank is \(O(n_1^{k-1})O(n_1)=O(n_1^k)\).
This gives the second group, contradicting Lemma~\ref{de:count}.
\end{proof}

\section{A further descent for two factors}\label{sec:extra}

\begin{pro}\label{pr:extra}
For the infinite family of Section~\ref{sec:descent}, suppose that
\(k\ge3\), \(d_0\le d_k\) and \(d_1=\cdots=d_{k-1}=0\).
Then \(r\le k-2\).
In particular, the family satisfies a nonzero polynomial relation
over $K$ in $f,\ldots,f^{(k-2)}$.
\end{pro}

\begin{proof}
Suppose \(r=k-1\ge2\), the only case left by
Proposition~\ref{pr:descent}. Let \(R(z,Y_0,\ldots,Y_r)\) be the
irreducible relation of Section~\ref{sec:pre}. At a zero \(a\)
of \(H\), put \(t=z-a\) and multiply \(R\) by a power of \(t\)
to obtain \(J\) with holomorphic coefficients, not all zero at \(a\).
Let \(m\) be the total degree of \(R\) in \(Y_0,Y_1\).
We claim that, apart from finitely many \(a\),
\begin{equation}\label{ex:top}
                 [Y_1^m]J(a,Y)\not\equiv0 .
\end{equation}
For \(m>0\) put \(b_0=y_0-ty_1,\ b_i=y_i\) for \(2\le i\le r\).
Then \(B(X)=J(z,b_0+tX,X,b_2,\ldots,b_r)\) has degree \(m\)
in \(X\) except for at most \(m\) choices of \(a\). Indeed the
part of \(R\) of degree \(m\) in \(Y_0,Y_1\), evaluated at
\((z-a,1)\), is a nonzero polynomial in \(a\) of degree at most
\(m\). By the invertible substitution and Section~\ref{sec:pre},
every relation in \(b,y_1\) is a multiple of \(B\). Hence the
\(b_i\) are independent and \(B\) is irreducible over \(K(b)\).

We recall a local fact used also below. For a polynomial with
meromorphic coefficients in \(t\) and parameters \(b\), take
its square-free part. For general \(b\) the leading coefficient
and discriminant are units times powers of \(t\). A loop about
zero permutes the roots, so \(t=w^e\) makes them single valued
for some \(e\ge1\). Cauchy's root bound gives at most poles in
\(w\). Each nonzero branch \(\lambda\) is therefore \(t^h\) times
a holomorphic unit in \(w,b\) for general \(b\). In particular
\(t\lambda_t/\lambda\to h\) and \(\lambda_{b_i}/\lambda=O(1)\).

If \eqref{ex:top} fails, \(m>0\) and \(B\) drops in degree at
\(a\) but remains nonzero. By the symmetric functions of the roots,
some branch \(\lambda\) has \(h<0\). Irreducibility of \(B\)
embeds \(F=K(b,y_1)\) into the field of germs by \(y_1\mapsto\lambda\).
Since \(B_X(\lambda)\ne0\), differentiating \(B(\lambda)=0\)
determines the derivative uniquely. With \(y_1'=b_2\) and
\(b_0'=-tb_2\), the chain rule gives
\[
 b_2=\lambda_z-tb_2\lambda_{b_0}
        +\sum_{i=2}^{r-1}b_{i+1}\lambda_{b_i}+y_k\lambda_{b_r}.
\]
Multiplying by \(t/\lambda\) gives \(ty_k\lambda_{b_r}/\lambda
\to-h\ne0\). Since \(\lambda_{b_r}/\lambda=O(1)\), we get
\(1/y_k=O(t)\). Thus \(P_0(y_0)=H/P_k(y_k)\to0\), and
\(y_0=b_0+t\lambda\) tends to a root \(\beta\) of \(P_0\).
Its multiplicity \(e\) satisfies \(e\le d_0\le d_k\), so
\[
 |y_k(y_0-\beta)|^e\asymp |H|/|y_k|^{d_k-e}\longrightarrow0 .
\]
Since \(\beta\) is locally constant in \(b\), the local fact above
gives \(\partial_{b_r}\log(y_0-\beta)=O(1)\). Hence
\(ty_k\lambda_{b_r}=y_k(y_0-\beta)\partial_{b_r}\log(y_0-\beta)\to0\),
contrary to \(ty_k\lambda_{b_r}/\lambda\to-h\ne0\) and
\(|\lambda|\to\infty\).

\step{The rank estimate.}
Take \(j=k-1\) in \eqref{de:columns}. At a zero \(a\) of \(H\)
the retained rows have \(c_0=\beta\), a root of \(P_0\).
Here \(I(s)=A+B(s)_{\underline k}\). If \(|S|\ge k-1\ge2\),
then \(A=0\), since the nonzero values of \((s)_{\underline k}\)
at positive integers are distinct. Thus \(S=\{1,\ldots,k-1\}\).
The coefficient in \eqref{ex:top} is independent of \(Y_0\)
by the definition of \(m\). Thus outside the finite exceptional
set the free entries satisfy the nonzero equation of bounded degree
\[
                  J(a,\beta,c_1,2!c_2,\ldots,r!c_r)=0 .
\]
Lemma~\ref{de:jets} with \(b=k-1\) now bounds the total truncated
rank by \(O((n\log(2n))^{k-2})\). This contradicts Lemma~\ref{de:count}
with the second group empty.
\end{proof}

\section{Common disks and pole multiplicities}\label{sec:disks}

For \(k\ge2\) write the minimal relation of Section~\ref{sec:pre} as
\begin{equation}\label{eq:relation}
       \Phi(z,f,f',\ldots,f^{(j)})=0\qquad(f\in\mathcal F).
\end{equation}
By Propositions~\ref{pr:descent} and~\ref{pr:extra}, \(j\le k-1\),
and \(j\le k-2\) under the hypotheses of the latter.

\begin{pro}\label{pr:disks}
At least one of the following alternatives holds.

For arbitrarily large \(n\), some \(n\) distinct members \(g\)
of \(\mathcal F\), one denoted by \(f\), are holomorphic on a disk
\(z=z_n+s_nw\), \(|w|\le2n\), \(s_n\ne0\), and satisfy there
\begin{equation}\label{di:disk}
 \begin{aligned}
 |f^{(i)}(z)|&>n &&(0\le i\le k),\\
 \left|\frac{g^{(i)}(z)}{f^{(i)}(z)}-1\right|&<1/n &&(0\le i\le k),\\
 \left|s_n\frac{f^{(i+1)}(z)}{f^{(i)}(z)}-1\right|&<1/n &&(0\le i<k).
 \end{aligned}
\end{equation}

Alternatively, \(H\) has infinitely many poles, the pole orders
of the solutions are bounded, and there is one sequence of
radii tending to infinity on which, for every fixed solution
\(g\) and integer \(l\ge0\),
\begin{equation}\label{di:poles}
 T=D N(R,g)+W\bar N(R,g)+o(T),\qquad m(R,g^{(l)})=o(T).
\end{equation}
\end{pro}

\begin{proof}
Let \(S\) be the set of zeros and poles of \(H\). It is nonempty
by \eqref{eq:growth}. Put \(\rho(z)=\operatorname{dist}(z,S)\)
on \(\Omega=\CC\setminus S\). Comparison with one point of \(S\)
gives \(\rho(z)\le C(1+|z|)\). Fix a zero \(\alpha\) of \(P_0\).
Every solution \(g\) is holomorphic on \(\Omega\) and omits
\(\alpha\) there.

\step{Rescaling the solutions together.}
Suppose the first alternative fails. Fix \(n\ge2\) for which no
such disk exists. Take \(D(n-1)+1\) distinct members of
\(\mathcal F\). We may add any one further solution to this list.
On \(\Omega\) put
\[
 \begin{aligned}
 B(z)&=\max\{(1+|z|)^k,\max_g|g(z)-\alpha|\},\\
 \lambda(z)&=\max\left\{\frac{k}{1+|z|},\frac{\max_g|g'(z)|}{B(z)}\right\}.
 \end{aligned}
\]
Along each segment in \(\Omega\), \(\log B\) is locally absolutely
continuous and \(|\dd\log B|\le\lambda|\dd z|\) almost everywhere.
Indeed, differentiate a term attaining the maximum. We claim that
\begin{equation}\label{di:local}
                      \rho(z)\lambda(z)\le C .
\end{equation}
Indeed, \(\rho\lambda\to m\) at each pole of order \(m\) by
the leading Laurent terms. Thus \eqref{di:local} also bounds \(m\).

If the bound fails, take \(\rho(a)\lambda(a)>4q\) for arbitrarily
large \(q\). Set \(r=\rho(a)/2\) and maximize
\((r-|z-a|)\lambda(z)\) on \(|z-a|\le r\), say at \(p\).
For \(t=1/\lambda(p)\), comparison with \(a\) gives
\(r-|p-a|>2qt\). Thus \(\rho(p)>2qt\) and
\(t\lambda(p+tw)\le2\) for \(|w|\le q\), by maximality.
Since \(\rho\lambda\) is locally bounded even at \(S\),
\(|p|\to\infty\) and \(2qt<\rho(p)\le C(1+|p|)\).
Hence \(A=B(p)\) satisfies \(A/(1+t)^k\to\infty\).
Integration from \(p\) gives
\[
 u_g(w)=\frac{g(p+tw)-\alpha}{A},\qquad
 |u_g(w)|\le e^{2|w|},\qquad \max_g|u_g'(0)|=1 ,
\]
where the equality holds eventually since \(kt/(1+|p|)\to0\).

By Montel's and Hurwitz's theorems take simultaneous entire
limits, each zero or zero-free. By Hadamard factorization they
have the form \(\gamma_g e^{b_gw}\), including \(\gamma_g=0\).
At least one is nonconstant by Cauchy's formula. As
\(A/t^i\to\infty\) for \(0\le i\le k\), monicity gives
\[
 \frac{t^W H(p+tw)}{A^D}
 =\prod_{i=0}^k\frac{P_i(g^{(i)}(p+tw))}{(A/t^i)^{d_i}}
 \longrightarrow \gamma_g^D b_g^W e^{Db_gw}.
\]
This common limit is nonzero. Hence all \(b_g=b\ne0\) and all
\(\gamma_g^D\) agree. At least \(n\) of the original members have
the same \(\gamma_g\). With \(s=t/b\), their functions
\(s^ig^{(i)}(p+sw)/A\) tend to the same nonvanishing
\(\gamma_g e^w\) for every \(0\le i\le k\).
On \(|w|\le2n\) this gives \eqref{di:disk} with any one of them
as \(f\), a contradiction.

\step{A common sequence of radii.}
Choose \(r_0>1\) with \(|z|=r_0\) disjoint from \(S\).
On \(|\zeta-z|\le\rho(z)/2\), integration of \eqref{di:local}
gives \(B(\zeta)\le e^C B(z)\). Thus Cauchy's estimate gives
\(|g^{(l)}(z)|\le C_l B(z)\rho(z)^{-l}\).
Only countably many rays meet \(S\) beyond \(r_0\). On every
other ray the derivative of \(\log B-l\log\rho\) is bounded
in modulus by \((C+l)/\rho\) almost everywhere, since distance
is Lipschitz with constant one. Integration from \(r_0\) and
averaging in polar coordinates give
\[
 m(R,g^{(l)})\le C_{g,l}\left(1+
        \int_{r_0<|z|<R}\frac{\dd A(z)}{|z|\rho(z)}\right).
\]
Put \(s=R+1/T\). By Borel's lemma \cite[Lemma~2.4(i)]{Hayman},
\(T(s,H)\le2T\) outside a set of finite linear measure depending
only on \(H\). Write \(d(z)=\min(|z|,s-|z|)\) and
\(\eta=\sqrt{\log(RT)/T}=o(1)\).
Where \(\rho\ge\eta d\), the integral is at most
\[
 \frac{2\pi}{\eta}\int_{r_0}^R
        \left(\frac1t+\frac1{s-t}\right)\dd t=O(\eta T).
\]
Elsewhere a nearest \(a\in S\) satisfies \(0<|a|<s\) and
\(|z-a|<2\eta d(a)\), since \(d(a)\ge d(z)-|z-a|\).
For \(\eta<1/4\) this gives \(|z|\ge |a|/2\). The integral of
\(2/(|a||z-a|)\) over this disk is \(8\pi\eta d(a)/|a|\).
Since \(d(a)/|a|\le2\log(s/|a|)\), the first main theorem at
\(s\) bounds the sum by \(O(\eta T)\).
Thus \(m(R,g^{(l)})=o(T)\) for any \(g\) added to the list,
and the equation gives \(m(R,H)=o(T)\).
Now \eqref{eq:poles} gives \eqref{di:poles}, and \(H\) has
infinitely many poles since \(\log R=o(T)\).
\end{proof}

\section{A nonconstant orbit of the limiting system}\label{sec:limit}

\begin{pro}\label{pr:orbit}
Suppose that the subfamily satisfying \eqref{eq:relation}
admits disks as in \eqref{di:disk} for arbitrarily large \(n\).
There are holomorphic germs \(X_0,\ldots,X_k\)
at \(w=0\), with \(X_0\) nonconstant, such that for
\(\partial=\dd/\dd w\),
\begin{equation}\label{di:orbit}
 \begin{aligned}
 X_i&=(\partial+1)^i X_0 \quad(0\le i\le k),\qquad
       \prod_{i=0}^k X_i^{d_i}=1,\\
 1&\le m_*=\operatorname{trdeg}_{\CC}\CC(X_0,\ldots,X_k)\le j .
 \end{aligned}
\end{equation}
\end{pro}

\begin{proof}
\step{The local flow.}
Write \(z=z_n+s_nw\), \(F_i=f^{(i)}(z)\) and \(x_i=g^{(i)}(z)/F_i\).
The \(n\) tuples tend uniformly to the tuple of ones and satisfy
\[
 G_n(w,x)=\prod_{i=0}^k\frac{P_i(F_ix_i)}{P_i(F_i)}=1 .
\]
Division by \(F_i^{d_i}\) makes each factor holomorphic near
\((x_i,1/F_i)=(1,0)\), with limit \(x_i^{d_i}\). For the product
\(G=\prod_i x_i^{d_i}\) we have \(G_{x_k}=d_k\ne0\) there.
The implicit function theorem with parameters \(1/F_i\) gives
\(x_k\) on a fixed neighborhood of \(\mathbf e=(1,\ldots,1)\)
in \(x=(x_0,\ldots,x_{k-1})\). By \eqref{di:disk} the system
\[
 \dot x_i=s_n(F_{i+1}/F_i)(x_{i+1}-x_i),\qquad 0\le i<k,
\]
converges locally uniformly to \(V_i=x_{i+1}-x_i\), with \(x_k\)
given by \(G=1\). The \(n\) initial points are distinct by uniqueness.
Write \(\phi_{n,t},\phi_t\) for the solution maps from zero to \(t\).
For small \(t\), \(\phi_{n,t}\to\phi_t\) locally uniformly by
continuous dependence. The only nearby equilibrium of \(V\) is
\(\mathbf e\), since equal coordinates must satisfy \(x_0^D=1\).

\step{A fact about common zeros.}
Let \(H_{a,n}\to H_a\) locally uniformly on a fixed polydisk about
zero in \(\CC^m\), all functions being holomorphic. Suppose the
\(H_{a,n}\), for all \(a\) together, have arbitrarily many distinct
common zeros tending to zero as \(n\to\infty\). Then the \(H_a\)
vanish on a common nonconstant holomorphic arc through zero.

If all limits vanish identically, take a line. Otherwise choose
the last axis so one limit has a zero of finite order \(d\) there.
For \(m=1\) this contradicts Rouch\'e's theorem. For \(m>1\)
write the variables as \((y,v)\). Inside a small fixed circle about
\(v=0\) the chosen function has \(d\) roots \(v_i(y)\) for small
\(y\), counted with multiplicity. The same holds for large \(n\).
For each finite linear combination \(L\) of the \(H_a\) form
\(\prod_{i=1}^d L(y,v_i(y))\), and do likewise for the approximants.
For the chosen function \(H\), integration around the circle gives
\[
 \sum_{i=1}^d L(y,v_i(y))^j=
 \frac{1}{2\pi\ii}\oint L(y,v)^j\frac{H_v(y,v)}{H(y,v)}\,\dd v .
\]
Thus the power sums for the approximants converge locally uniformly
for \(1\le j\le d\). By Newton's identities the products are
holomorphic and converge locally uniformly too.

The projected common zeros are zeros of every such product and
each fiber has at most \(d\) points. Induction gives a common arc
in \(y\). Along it the roots become holomorphic after a power
substitution. Indeed, \(\prod_i(v-v_i(y))\) has holomorphic
coefficients by the same contour argument. Apply
Section~\ref{sec:extra} to its square-free part over the
meromorphic germs and use boundedness at zero. One branch must
annihilate all \(H_a\). Otherwise choose for each branch a function
not identically zero on it. A general linear combination of these
functions is nonzero as a germ on every branch, a contradiction.

\step{A relation along the limiting flow.}
Let \(M\) be the row of monomials in \(x_0,\ldots,x_j\) through
the degree of \(\Phi\) in \eqref{eq:relation}. Choose distinct
small times \(t_a\to0\) avoiding the poles and common zeros of
the coefficients of
\(\Phi(z_n+s_nt,F_0(t)x_0,\ldots,F_j(t)x_j)\) for every \(n\).
Only countably many times are excluded. At \(t_a\) normalize
the coefficient column \(c_{a,n}\) to norm one. Pass to a diagonal
subsequence with \(c_{a,n}\to c_a\ne0\). The \(n\) initial points
satisfy \(M(\phi_{n,t_a}(x))c_{a,n}=0\) and tend to \(\mathbf e\).
Thus a nonconstant arc \(\gamma(u)\) through \(\mathbf e\)
satisfies \(M(\phi_{t_a}(\gamma))c_a=0\) for every \(a\).

Each row \([u^l]M(\phi_t(\gamma(u)))\) consists of exponential
polynomials in \(t\). Indeed, since \(V(\mathbf e)=0\), the operator
\(V\) acts on Taylor polynomials at \(\mathbf e\) truncated at
degree \(l\). Composition with \(\phi_t\) on this space is its
matrix exponential, by differentiation in \(t\). Thus these rows
extend to all \(t\). All minors of full column size vanish at
the \(t_a\), hence identically. Border a largest minor not identically
zero by one more column. Its signed maximal minors, extended by
zeros, give a nonzero column \(c(t)\) of exponential polynomials
annihilated by every row. Thus
\[
                   M(\phi_t(\gamma(u)))c(t)=0
\]
as a germ in \(u\) for every finite \(t\). Indeed, composing
small time maps at the fixed point gives \(\phi_t\) as a germ
with inverse \(\phi_{-t}\). Its Taylor coefficients are given
by the same matrix exponentials.

Let \(T\) tend to infinity on a ray where the real parts of
the distinct exponents times \(T\) are distinct. For the dominant
term \(T^b e^{\lambda T}c_*\) we have
\[
          \frac{c(T+t)}{T^b e^{\lambda T}}\longrightarrow
                     e^{\lambda t}c_*,\qquad c_*\ne0 .
\]
Fix a neighborhood of \(\mathbf e\) common to all the small time
maps \(\phi_{t_a}\). For each finite \(T\) the nonconstant arc
\(\phi_T\circ\gamma\) lies there on some parameter disk about zero.
By the flow law and the identity theorem,
\(M(\phi_{t_a}(x))c(T+t_a)=0\) on this arc for every \(a\).
Take \(T_\nu\to\infty\) on the ray. Even if the disks shrink,
each arc contains \(\nu\) distinct common zeros within \(1/\nu\)
of \(\mathbf e\). Divide by \(T_\nu^b e^{\lambda T_\nu}\)
and apply the common zero assertion again. We get
\(\xi\ne\mathbf e\) arbitrarily near \(\mathbf e\) with
\(M(\phi_{t_a}(\xi))c_*=0\) for all \(a\).
Set \((X_0,\ldots,X_{k-1})=\phi_w(\xi)\) and recover \(X_k\)
from \(G=1\). Then \(M(X)c_*=0\) by the identity theorem.
We have \(X_{i+1}=(\partial+1)X_i\) for \(i<k\). Thus \(X_0\)
is nonconstant since \(V(\xi)\ne0\). Choose a relation of least
order \(l\le j\) and least degree in \(X_l\). Its partial derivative
in \(X_l\) does not vanish identically by minimality.
As in Section~\ref{sec:pre}, differentiation expresses \(\partial X_l\)
in \(\CC(X_0,\ldots,X_l)\). This field therefore contains all
\(X_i\) and has transcendence degree \(l\ge1\).
\end{proof}

\section{The possible limiting orbits}\label{sec:orbit}

\begin{pro}\label{pr:class}
For \(k\ge2\), every nonconstant local solution of
\eqref{di:orbit} with \(m_*\le k-1\) satisfies
\[
      m_*=k-1,\qquad k\ \text{odd},\qquad
      d_0=d_k,\qquad d_1=\cdots=d_{k-1}=0 .
\]
\end{pro}

\begin{proof}
Following \cite{ZZYL}, put \(D=\dd/\dd w,\ r=k-1,\ x_i=X_i\),
\(n_i=d_i,\ q=\sum_i n_i,\ m=m_*\). Thus \(1\le m\le r\).
By \eqref{di:orbit}, \(x_{i+1}=(D+1)x_i\) for \(i<k\),
and differentiating \(\prod_i x_i^{n_i}=1\) determines \(Dx_k\).
Since \(x_k\not\equiv0\), also \(x_r\not\equiv0\).
If \(\tau=x_k/x_r\) were constant, \(g=e^w x_0\) would satisfy
\(g^{(k)}=\tau g^{(r)}\). Thus \(g\) would be entire of order
at most one and zero-free by \(\prod_i(g^{(i)})^{n_i}=e^{qw}\).
Hadamard factorization gives \(g=ce^{bw}\) and the product gives
\(b=1\), a contradiction.

\step{A polynomial and its coefficients.}
Adjoin independent variables \(Z,s\) with \(DZ=1,\ Ds=s\).
For \(DX=0\) put
\[
 P(X)=s\sum_{i=0}^r x_i\frac{(X-Z)^i}{i!},\qquad
 A=\frac{(X-Z)^r}{r!}.
\]
Put \(f_i=P^{(i)}(Z)=sx_i\) for \(0\le i\le r\). Since \(D(sx_i)=sx_{i+1}\), consecutive
terms cancel on differentiation. Thus
\begin{equation}\label{aut:product}
 DP=\tau f_r A,\qquad s^q=\tau^{n_k}W,\qquad
 W=f_r^{n_k}\prod_{i=0}^r f_i^{n_i}.
\end{equation}
These identities recover \(s,x\) algebraically from \(Z,\tau,P\).
Since \(Z,\tau\) are independent, the coefficients of \(P\) have
transcendence degree \((m+2)-2=m\) over \(\CC(Z,\tau)\).

Choose constant linear coordinates on the coefficients of \(P\).
While more than \(m\) remain, take a nonzero polynomial relation
over \(\CC[Z,\tau]\). We may take a homogeneous part since \(s\)
is independent of \(Z,x\). Cancel common powers of \(\tau\).
Choose the last axis where this part at \(\tau=0\) is nonzero
for general \(Z\). By homogeneity its value on the axis vector
is the leading coefficient in the last coordinate. This depends
only on \(Z,\tau\). Set that coordinate aside and repeat.
The \(m\) remaining coordinates \(u=\pi P\) are independent
over \(\CC(Z,\tau)\), and all others are algebraic over \(\CC(Z,u,\tau)\).

\step{Expansion at \(\tau=0\).}
By Section~\ref{sec:extra} a common substitution \(\tau=t^e\)
splits all coordinate minimal polynomials over the field of
meromorphic germs for general \(Z,u\). Extend the base embedding
to an algebraic closure as in \cite[Proposition~1.11]{HuYang}.
All conjugate tuples then consist of these germs.
Recovering the omitted coordinates in reverse order gives boundedness by
Cauchy's root bound, so the singularity is removable. All Taylor
coefficients are algebraic over \(\CC(Z,u)\). Indeed each
\(t\)-derivative is algebraic, and we may cancel common powers
of \(t\) in its equation before setting \(t=0\).

Put \(\delta=\sum_j(\pi_j A)\partial_{u_j}\) and \(C=D\tau/\tau\).
Since \(Du=\tau f_r\pi A\) and \(DW=(q-n_k C)W\), the chain rule gives
\begin{equation}\label{aut:coordinates}
 \begin{aligned}
 D&=\partial_Z+\tau f_r\delta+\tau C\partial_\tau,\\
 C&=\frac{qW-W_Z-\tau f_r\delta W}{n_k W+\tau W_\tau}.
 \end{aligned}
\end{equation}
The chain rule applies since the extension of \(\CC(Z,u,\tau)\)
is separable. If \(W\) starts with \(w_0\tau^\nu\), \(\nu\ge0\),
then \(C\) is regular in \(t\) and
\(C_0=C|_{t=0}=(q-(w_0)_Z/w_0)/(n_k+\nu)\).
By \eqref{aut:product}, \(T=P|_{t=0}\) is independent of \(Z\)
and \(\pi T=u\).

Fix general \(u\). At \(1/Z=0\), Section~\ref{sec:extra} gives
\(y_Z/y=O(1/Z)\) for every nonzero algebraic function \(y\).
Thus \(C_0\to q/(n_k+\nu)>0\), and \(y_Z+hC_0y=0\) has no
nonzero algebraic solution for \(h>0\). If \(f_r\) started with
\(y\tau^h\), \(h>0\), then \(Df_r=\tau f_r\) would give precisely
this equation. Hence \(\deg T=r\) and \(W|_{t=0}\ne0\).

For \(h>0\) in steps of \(1/e\), write \(P_h=[\tau^h]P\)
and \(C_h=[\tau^h]C\). By \eqref{aut:product},
\[
 (\partial_Z+hC_0)P_h=[\tau^{h-1}]f_r(A-\delta P)
                     -\sum_{0<j<h}(h-j)C_j P_{h-j}.
\]
Here negative indices give zero. Since the denominator in
\eqref{aut:coordinates} has nonzero constant term, \(C_j\) uses
only coefficients through \(j\). Thus \(T\) determines all \(P_h\)
by uniqueness. Replacing \(t\) by any \(\zeta t\), \(\zeta^e=1\),
fixes \(T\) and hence \(P\). Thus only integer powers of \(\tau\) occur.

Put \(\alpha_i=n_i/n_k\). We now have
\[
 C_0=\sigma-b,\qquad \sigma=q/n_k,\qquad
 b=\sum_{i<r}\alpha_i\frac{T^{(i+1)}(Z)}{T^{(i)}(Z)} .
\]
For polynomial \(R\), any algebraic solution of
\(y_Z+hC_0y=R\), \(h>0\), is rational since its conjugates coincide
by uniqueness. At a pole of \(y\), the residue of \(y_Z/y-hb\)
would be negative since \(b\) has only simple poles of positive
residue. This would give a pole on the left. Thus \(y\) is
polynomial, vanishes at every pole of \(b\), and has degree at
most \(\deg R\) by comparison at infinity.

Also \(x_{r-1}/x_r\) tends to \(T^{(r-1)}(Z)/T^{(r)}=Z+c(u)\).
A polynomial relation with \(\tau\) over \(\CC\), after removing
common powers of \(\tau\), would make this limit constant. Thus \(m\ge2\).

\step{Choice of parameters.}
Put \(a=T^{(r)}\) and \(Y=\sigma r![\tau]P/a\), where \([\tau]P\)
is the linear coefficient. By \eqref{aut:coordinates},
the coefficient of \(\tau\) in \(DP=\tau f_r A\) gives
\begin{equation}\label{aut:test}
       Y+(Y_Z-bY)/\sigma=(X-Z)^r-r!\delta T .
\end{equation}
Thus all coefficients of \(Y\) in \(X\) are polynomials in \(Z\)
of degree at most \(r\), vanishing at all roots of \(T\).
We show that the highest \(m\) coefficients of \(T\) are local coordinates.

Suppose first that \(T\) has simple roots. If the nonconstant
coefficients of \(T\) had Jacobian rank below \(r\), some nonzero
linear combination of the coefficients of \(X,\ldots,X^r\)
would annihilate all \(T_{u_j}\). Apply it to \eqref{aut:test}
with \(u\) fixed. The right side is a nonzero polynomial in \(Z\)
of degree below \(r\), from \((X-Z)^r\). The same combination
of the coefficients of \(Y\) has degree below \(r\) and vanishes
at all \(r\) roots, a contradiction. Thus \(m=r\) and the
nonconstant coefficients are local coordinates.

If \(c_0\) is a multiple root, it varies holomorphically near
general parameters by the implicit function theorem for the
square-free part. As \(T'(c_0)=0\), we have \((\delta T)(c_0)=0\).
Thus for \(v=Z-c_0\), \(y=(-1)^rY(c_0,Z)\) satisfies
\(y'+(\sigma-b)y=\sigma v^r\). At infinity this gives leading
term \(v^r\). Write
\[
 \frac{\sigma v^r}{y}=\sigma+\frac{y'}y-b
                    =\sigma+\sum_{i=1}^N\frac{\rho_i}{v-a_i}.
\]
Indeed the left side is regular at zero. Its poles, the nonzero
roots \(a_i\) of \(y\), are simple by the middle expression.
Their residues are locally constant at general parameters,
since those of \(b\) take finitely many values. The left side
equals \(\sigma v^N/\prod_i(v-a_i)\). Differentiate in any
parameter at fixed \(v\). Comparing powers through \(N-1\) in
\(\sum_i\rho_i\dot a_i/(v-a_i)^2=O(v^N)\) gives
\[
 \sum_i\frac{\rho_i\dot a_i}{a_i^2}(1/a_i)^j=0
                  \qquad(0\le j<N).
\]
The Vandermonde determinant is nonzero, so all \(\dot a_i=0\).

Every root of \(T\) is \(c_0\) or some \(c_0+a_i\). With their mean
\(\mu\), counted with multiplicity, we have \(T(X)=aQ(X-\mu)/r!\)
for fixed monic \(Q\). Thus \(u=\pi T\) depends only on \(a,\mu\),
so \(m=2\). The two highest coefficients determine \(a,\mu\).

\step{The linear coefficient.}
In either case \(u_i=P^{(i)}(0)\), \(r-m<i\le r\), give local
coordinates by the implicit function theorem. Indeed, their
Jacobian in the old parameters is invertible at \(\tau=0\).
Use \(\pi,\delta\) for this choice and recompute \([\tau]P\)
with the new \(u\) fixed. Equations \eqref{aut:coordinates}
and \eqref{aut:test} give the same degree and vanishing bounds
for \(Y\), and now \(\deg_X Y\le r-m\).

In the multiple root case we need \(T(Z)\mid P(Z)\) near \(\tau=0\).
In the original projection the leading coefficients at \(\tau=0\)
depend only on \(Z\). Thus the root bounds exclude a fixed finite
set of \(Z\). All roots of \(T\) move with \(\mu\), so they avoid
this set for general parameters.

Apply a general linear form to the conjugate coefficient tuples
of \(P\). The monic polynomial of these values has bounded rational
coefficients near each root of \(T\), so they extend holomorphically.
By uniqueness in the recurrence for \(P_h\), distinct tuples
have distinct initial tuples. These are independent of \(Z\),
so the linear form still separates them at the root.
The implicit function theorem extends each value and a basis
of such forms recovers \(P\). The new parameters remain valid
since their initial Jacobian is independent of \(Z\).

Near a root we claim that \(W(Z,u,\tau)=0\) requires
\(W(Z,u,0)=0\). Otherwise choose a counterexample of least
multiplicity \(l\) in \(\tau\). Keep \(W(Z,u,0)\ne0\) nearby.
Rouch\'e's theorem keeps the count at \(l\), so minimality
prevents splitting. The implicit function
theorem applied to \(\partial_\tau^{l-1}W\) gives
\(W=(\tau-\rho(Z,u))^l V\), with \(V\ne0\) and \(\rho\ne0\).
In \eqref{aut:coordinates} the denominator is
\((\tau-\rho)^{l-1}(l\tau V+O(\tau-\rho))\). The numerator
vanishes to order at least \(l-1\), so \(C\) is holomorphic.
Since \(DW/W=q-n_k C\), \(D(\tau-\rho)\) vanishes on the graph.
Thus \(D\) preserves vanishing there. As \(W\) vanishes identically
on this connected graph, so does some factor \(f_i\) by the
identity theorem. Repeated use of \(Df_i=f_{i+1}\) gives
\(f_r=0\), contrary to \(f_r=a\ne0\). This proves the claim.

Fix \(u\) and isolate each root of \(T\) from the other zeros of
\(W(Z,u,0)\). Since \(n_0>0\), the zeros of \(f_0\) cannot move.
Rouch\'e's theorem preserves their multiplicities. Thus \(f_0/T(Z)\)
is a holomorphic unit and \(T(Z)\mid Y(Z,Z)\).

Put \(x=X-\mu,\ t=Z-\mu\). Since \(u_r=a,\ u_{r-1}=-a\mu\),
we have \(\delta a=1,\ a\delta\mu=t\). Hence \eqref{aut:test} becomes
\[
 Y+(Y_t-bY)/\sigma=(x-t)^r-Q(x)+tQ'(x).
\]
Write \(b=p/t+O(t^{-2})\). Both \(b\) and \(\partial_t\) lower
total degree by one at infinity, so \(Y\) has leading part
\((x-t)^r-x^r+rtx^{r-1}\). On the diagonal its leading term is
\((r-1)t^r\). Divisibility gives \(Y(t,t)=(r-1)Q(t)\).
Now set \(x=t\) in the equation for \(Y\). The right side has
no term of degree \(r-1\) since \(Q\) is centered. Differentiating
the leading part at fixed \(x\) before setting \(x=t\) gives
\((\partial_tY)(t,t)=rt^{r-1}+O(t^{r-2})\). Hence \((r-1)p=r\).

Return to \(X,Z\). At a multiple root \(c_0\), every coefficient
of \(Y\) vanishes at \(Z=c_0\). Thus \(Y(c_0,Z)-Y(Z,Z)\) is
divisible by \((Z-c_0)^2\). Since \(T(Z)\mid Y(Z,Z)\), the
function \(Y(c_0,Z)\) has a zero of order at least two.
The residue identity above still applies since \((\delta T)(c_0)=0\).
As \(p\) is the sum of the positive residues of \(b\), we get
\[
 2\le\ord_{Z=c_0}Y(c_0,Z)=\Res_{Z=c_0}b\le p=r/(r-1).
\]
Thus \(r=p=2=m\).

\step{The next coefficient.}
In both cases \(m=r\). Thus \(Y\) is independent of \(X\)
and is divisible by \(T(Z)\). Since \(\pi(1)=0\), comparing
\(Z^r\) in \eqref{aut:test} gives \(Y=(-1)^r r!T(Z)/a\).
Put \(\varepsilon=(-1)^r,\ c=\varepsilon/\sigma\). We have
\[
 T(X)=F(u)+\sum_{i=1}^r u_i X^i/i!,\qquad
 \delta=\sum_{i=1}^r\frac{(-Z)^{r-i}}{(r-i)!}\partial_{u_i}.
\]
Let \(h=T'(Z)/T(Z)\) and \(L=\log(f_0/T(Z))\).
Only the constant term of \(P\) varies with \(\tau\), so \(f_1=T'(Z)\).
Write \(L=c\tau+c^2J\tau^2/2+O(\tau^3)\), where \(J\) is
algebraic in \(Z\). By \eqref{aut:test},
\begin{equation}\label{aut:first}
 a\delta T(X)=a A-c\{T'(Z)+(\sigma-b)T(Z)\}.
\end{equation}
At \(X=Z\) we have \(A=0\). Taking logarithmic derivatives of
\(f_0/T(Z)\) and of the product in \eqref{aut:product} gives
\begin{align*}
 DL&=h(e^{-L}-1)+c\tau(h+\sigma-b),\\
 C&=\sigma-b-(1+\alpha_r)\tau+\alpha_0 h(1-e^{-L}).
\end{align*}
Indeed, \(Df_0=f_1\), \(DT(Z)=T'(Z)+\tau a\delta T(Z)\)
and \(Df_r=\tau f_r\). The second line gives
\(C_1=-(1+\alpha_r)+c\alpha_0h\). Thus
\([\tau^2]DL=cC_1+c^2(J'+2(\sigma-b)J)/2\).
Comparing this with the first line and dividing by \(c^2/2\) gives
\[
 J'+2(\sigma-b)J+2\alpha_0 h-2(1+\alpha_r)/c=h(1-J).
\]
Multiplying by \(T=T(Z)\) yields
\[
 (TJ)'+2(\sigma-b)TJ
 =2\varepsilon\sigma(1+\alpha_r)T+(1-2\alpha_0)T'.
\]
As for \(Y\), \(TJ\) is polynomial of degree at most \(r\) and
vanishes at every root of \(T\). At a double root \(f_0/T\)
is a holomorphic unit, so \(J\) is regular there too. Thus
\(J\) is constant.
Comparing leading terms and then substituting gives
\[
 J=\varepsilon(1+\alpha_r),\qquad 2Jb=(J-1+2\alpha_0)h .
\]
Since \(J\ne0\), write \(b=\beta h\) with \(\beta\) constant. Put
\(\gamma=(1-\beta)/\sigma\). Comparing \(Z^{r-1}\)
and the constant term in \eqref{aut:first} at \(X=0\) gives
\[
 F_{u_1}=u_{r-1}/a+\gamma,\qquad F_{u_r}=-\varepsilon(F+\gamma u_1)/a .
\]
Equating mixed partials and multiplying by \(-a\) gives
\(u_{r-1}/a=\varepsilon(u_{r-1}/a+2\gamma)\).
The ratio varies freely, so \(\varepsilon=1,\ \gamma=0\).
Hence \(k\) is odd, \(\beta=1\) and \(2\alpha_0=1+J=2+\alpha_r\).
Comparing \(1/Z\) in \(b=T'/T\) gives
\[
        r=\sum_{i<r}(r-i)\alpha_i\ge r\alpha_0\ge r .
\]
Equality forces \(\alpha_0=1\) and \(\alpha_i=0\) for \(1\le i\le r\).
\end{proof}

\section{Common poles of bounded order}\label{sec:poles}

\begin{pro}\label{pr:poles}
Suppose \(H\) has infinitely many poles. An infinite family of
distinct solutions of \eqref{eq:product} with bounded pole orders
cannot satisfy \eqref{di:poles}.
\end{pro}

\begin{proof}
By \eqref{di:poles} and boundedness of the orders,
\(B(R)=\bar N(R,g)\asymp T\). Write \(B_m(R)\) for its part
from poles of order \(m\). Pass to a subsequence with
\(B_m(R)/B(R)\to p_m\). Then \(\sum p_m=1\). Put \(x=\sum m p_m\).

Fix \(L\ge2\) distinct solutions \(g_j\). Give \(g^{(i)}\) weight
\(x+i\) and add weights in products to define \(w_x\). Over
differential monomials \(M_i\) minimize
\[
 S=\sum_{i=1}^L w_x(M_i),\qquad
          \Delta=\det[M_i[g_j]]_{j,i=1}^L\not\equiv0 .
\]
The powers \(1,g,\ldots,g^{L-1}\) give a Vandermonde determinant.
Only finitely many monomials, say \(n_A\), have weight at most
\(A\). Hence the minimum exists and \(S/L\ge A(1-n_A/L)\), so
\(S/L\to\infty\). By multilinearity \(S\le\sum_i u_i\) also for
independent polynomial columns over \(K\) of weights at most \(u_i\).

\step{The first nonzero coefficient.}
At a common pole \(a\) of order \(m\) write \(t=z-a\) and
\(F=g_1=\gamma t^{-m}(1+O(t))\). By \eqref{eq:principal},
\(g/F=c+\sum_{p\ge1}b_{m+p}t^{m+p}\) with \(c^D=1\).
Give \(c,b_i\) weights \(0,i\), respectively. Put
\(X_j=t^{m+j}g^{(j)}/\gamma\). Termwise differentiation gives
\[
 [t^h]X_j=(h-m)_{\underline j}[t^h]\big((t^mF/\gamma)(g/F)\big).
\]
Thus the coefficients through index \(m\) are multiples of \(c\).
At \(i=m+p>m\) we get \((p)_{\underline j}b_i\) plus terms
of lower weight. Replacing \(g^{(j)}\) by \(X_j\) in
\(\Delta\) gives order \(l=\ord_a\Delta+\sum_i w_m(M_i)\).
By multilinearity some coefficient columns at indices \(h_i\)
with \(\sum h_i=l\) are independent. Each uses products of
weight at most \(h_i\).

\step{Reduction of the indices.}
For \(h>0\), \([t^h]\prod_{j=0}^k X_j^{d_j}\) is a sum of products
of weight below \(h\). Indeed, multiply \eqref{eq:product} by
\(t^{Dm+W}/\gamma^D\). The right side is fixed, and each lower
term of \(P_j\) brings a positive power of \(t^{m+j}\).
For \(h>m\) the coefficient of \(b_h\) is
\(c^{D-1}\prod_j(-m)_{\underline j}^{d_j}\) times the sum in
\eqref{eq:poleindex} evaluated at \(h-m\), by taking index \(h\)
in one factor. Choose \(B\ge m+k\) beyond the integer roots
in \(h\) of this degree \(k\) polynomial. Thus we can eliminate
all \(b_h\) with \(h>DB\) in descending order without increasing
weight, since \(c^D=1\).
Put \(i=m+p\le B\), \(p\ge1\), and \(D_p=\sum_{j=0}^{\min(p,k)}d_j\).
At index \(iD_p\) only one term of full weight avoids indices above \(i\), namely
\[
 c^{D-D_p} b_i^{D_p}\prod_{j\le p}(p)_{\underline j}^{d_j}
                        \prod_{j>p}(-m)_{\underline j}^{d_j}.
\]
Indeed indices \(1,\ldots,m\) lose weight. For \(j>p\), indices
\(m+1,\ldots,i\) give zero, forcing index \(i\) in all remaining
factors. Thus we can replace \(b_i^{D_p}\) by terms of lower
weight or terms of equal weight containing a higher index, at
most \(iD_p\le DB\). This terminates. At fixed weight each step
increases the exponent list read from \(b_{DB}\) downwards in
lexicographic order, and there are only finitely many such lists.

We now represent these local coefficients by columns over \(K\).
Since \(t^{-m}(g/F)'=\sum_{p\ge1}(m+p)b_{m+p}t^{p-1}\), we have
\[
 c=(g/F)(a),\qquad b_{m+p}=Y_p(a),\qquad
 Y_p=\frac{(t^{-m}(g/F)')^{(p-1)}}{(m+p)(p-1)!}.
\]
Each \(Y_p\) is linear in \(g,\ldots,g^{(p)}\) over \(K\).
Its coefficients may have poles at \(a\), but the whole expression
is holomorphic there on every row.

Since \(x\ge1\), the lower terms in \eqref{eq:product} express
\(\prod_j(g^{(j)})^{d_j}\) at weight at most \(Dx+W-1\).
If we can lower the weight of \(U^sV\) by one, we can do the
same for \(U^{s-1}U'V^2\), since
\[
             sU^{s-1}U'V^2=V(U^sV)'-V'(U^sV).
\]
Indeed, for \(U=g^{(j)}\) the right side has weight at most
\(s(x+j)+2w_x(V)\), since differentiation adds at most one.
Take \(U\) of lowest order with all its copies in \(U^s\).
Each step removes one copy and introduces only higher derivatives.
Stopping at order \(p\ge k\) gives the same reduction for
\((g^{(p)})^{N_p}\), where \(N_p\) depends only on \(p,d_0,\ldots,d_k\).

For \(B<m+p\le DB\) this expresses \(Y_p^{N_p}\) at weight
at most \(N_p(x+p)-1\). Terms containing a lower derivative
already satisfy this bound. Put
\[
 \beta_m=\max_{B<m+p\le DB}\frac{x+p-1/N_p}{m+p}.
\]
Then \(0<\beta_m<1\) for \(m\ge x\), while
\(\beta_m\le1+(x-m)/B\) for \(m<x\).
Group copies of \(Y_p\) in blocks of \(N_p\). The remaining
exponents are below \(N_p\) for \(m+p>B\), below \(D_p\) for
\(m+p\le B\), and below \(D\) for \(c\). Their weight is bounded
by \(C_m\) per product, independently of \(a,L,h_i\). Thus each coefficient column at \(h_i\) is the value
at \(a\) of a polynomial column of weight at most \(\beta_m h_i+C_m\).
The reductions preserve the values on all rows. The resulting
determinant is nonzero at \(a\), so minimality gives
\(S\le\beta_m l+C_mL\).

\step{Jensen's formula.}
Choose \(B\) separately for each \(m\), independently of \(L\).
Fix it for \(m\ge x\). Since at least one such \(p_m\) is positive,
\(\sum_{m\ge x}p_m/\beta_m>\sum_{m\ge x}p_m\). Increasing \(B\)
for \(m<x\) now gives \(\sum_m p_m/\beta_m>1\).
Substitute \(l=\ord_a\Delta+\sum_i w_m(M_i)\).
The original \(\Delta\) has no other poles. Summing the local
bounds and using Jensen's formula and \eqref{di:poles} gives
\begin{align*}
 \sum_m B_m(R)\left(\frac{S-C_mL}{\beta_m}-\sum_i w_m(M_i)\right)
 &\le N(R,1/\Delta)-N(R,\Delta)\\
 &\le m(R,\Delta)+O_\Delta(1)=o(T).
\end{align*}
Divide by \(SB(R)\) and pass to the limit for fixed \(L\).
Since \(\sum_m p_m w_m(M_i)=w_x(M_i)\), we obtain
\[
 1<\sum_m p_m/\beta_m\le 1+(L/S)\sum_m p_m C_m/\beta_m .
\]
Letting \(L\to\infty\) gives a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:pre} settles rational \(H\) and translated
monomials. Proposition~\ref{pr:first} proves the assertion for
\(k=1\). Suppose that \(k\ge2\) and that the remaining equation
has infinitely many solutions. Propositions~\ref{pr:descent}
and~\ref{pr:extra} give the common relation \eqref{eq:relation}
on the family chosen in Section~\ref{sec:pre}.

Apply Proposition~\ref{pr:disks} to this family.
If \eqref{di:disk} holds, Proposition~\ref{pr:orbit} gives a
nonconstant orbit with \(1\le m_*\le j\le k-1\).
By Proposition~\ref{pr:class}, \(m_*=k-1\) and the hypotheses
of Proposition~\ref{pr:extra} hold. But then \(j\le k-2\),
a contradiction. The remaining possibility \eqref{di:poles}
with bounded pole orders is ruled out by Proposition~\ref{pr:poles}.
This proves the theorem.
\end{proof}

\section*{Declaration}

This paper is a first draft. It will be revised.

ChatGPT (OpenAI) assisted with the calculations, the development
and checking of the arguments, and the preparation of this draft.

\end{document}